\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[spanish]{babel}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{framed}
\usepackage[margin=2.5cm]{geometry}

\newtheorem{teorema}{Teorema}[section]
\theoremstyle{remark}
\newtheorem*{idea}{Idea en una frase}
\newtheorem*{ejemplo}{Ejemplo}

\newcommand{\Xn}{X_n}

\newenvironment{aviso}{\begin{leftbar}\small\noindent}{\end{leftbar}}

\title{Optimizaciones, refinamientos y verificaciones\\
del preprint \emph{Elliptic Curve Discrete Logarithms in $L[1/2]$ Time}\\
(K.~Zhang, 16-dic-2026)}
\author{Rogger G. Díaz}
\date{19 de diciembre de 2026}

\begin{document}
\maketitle

\begin{aviso}
\textbf{Lectura honesta antes de empezar.} El preprint que analizamos (K.~Zhang, \emph{Elliptic Curve Discrete Logarithms in $L[1/2]$ Time}) afirma algo enorme: un algoritmo para romper el logaritmo discreto en \emph{cualquier} curva elíptica en tiempo subexponencial. El propio preprint dice que fue generado en su mayor parte por IA y que ninguna persona lo ha revisado. \textbf{Este documento no lo valida.} Lo que hacemos es entender su estructura y demostrar, paso a paso, algunas mejoras y comprobaciones que sí se pueden verificar de forma independiente.
\end{aviso}

\section{El problema sencillamente}

Una curva elíptica sobre un cuerpo finito es un conjunto de puntos en el que se pueden \emph{sumar} puntos. Si $P$ es un punto y sumamos $P$ consigo mismo $x$ veces, obtenemos otro punto $Q=[x]P$.

\begin{itemize}
\item Calcular $Q$ a partir de $x$ es \textbf{fácil}.
\item Encontrar $x$ a partir de $P$ y $Q$ es el \textbf{logaritmo discreto}, y se cree \textbf{difícil}.
\end{itemize}

De esa dificultad depende buena parte de la criptografía moderna (firmas, intercambio de claves). Por eso una afirmación de ``algoritmo rápido para todas las curvas'' exige una verificación muy cuidadosa.

\paragraph{¿Qué significa ``tiempo $L[1/2]$''?}
Si el campo tiene $q$ elementos, el tiempo exponencial sería del orden de $q^{1/2}$ (probar casi todo). El tiempo $L[1/2]$ es
\[
\exp\!\Bigl(c\sqrt{\ln q\,\ln\ln q}\Bigr),
\]
que crece mucho más despacio que $\sqrt q$ pero más rápido que cualquier polinomio en $\ln q$. Se llama \emph{subexponencial}.

\section{La idea del preprint en cinco pasos}

Pensemos en una cerradura de combinación: queremos encontrar el número $x$ que abre.

\begin{enumerate}
\item \textbf{Un ``detector'' de soluciones.} Se construye una cantidad $\Omega(i)$ (usando unas estructuras llamadas \emph{redes elípticas}) que vale cero salvo cuando $i$ es una solución, es decir, $[i]P=Q$.
\item \textbf{Escribir $i$ en dígitos.} Cada candidato $i$ se escribe como un vector de dígitos pequeños, como escribimos 372 como $(3,7,2)$.
\item \textbf{Sumar sobre esferas.} En vez de probar los candidatos uno a uno, se suman los detectores de todos los vectores con la misma longitud $\|x\|^2=J$. Si hay una solución, para alguna esfera la suma es distinta de cero.
\item \textbf{Recuperar los dígitos.} Con una esfera ``positiva'', se fijan los dígitos de uno en uno hasta reconstruir la solución.
\item \textbf{Calcular esas sumas gigantes sin enumerarlas.} Esta es la parte técnica más pesada: se usan funciones theta y sumas gaussianas sobre retículos para evaluar la suma sin recorrer todos sus términos.
\end{enumerate}

\begin{idea}
En lugar de buscar la solución entre muchos candidatos, el algoritmo mide ``cuánta solución hay'' en un grupo entero de candidatos a la vez, y va acotando.
\end{idea}

\section{De dónde sale el número $\sqrt{12}$}

El coste total del algoritmo se resume en una fórmula con dos sumandos:
\begin{equation}\label{eq:T}
T\;\approx\; Y^{a}\;+\;Y^{b}\cdot n^{d/2}.
\end{equation}
Aquí $n$ es el tamaño de la entrada en bits, $Y$ es un número enorme que depende de cómo se reparten los dígitos, y $d$ es el número de grupos en que se reparten. En el preprint, $a=10$ y $b=6$.

\paragraph{El balancín.} El parámetro $d$ funciona como un balancín:
\begin{itemize}
\item Si $d$ es \textbf{pequeño}, $Y$ es muy grande (pocos grupos, cada uno enorme) y el primer sumando domina.
\item Si $d$ es \textbf{grande}, el factor $n^{d/2}$ explota y domina el segundo sumando.
\end{itemize}
Hay un punto intermedio donde el coste es mínimo. Escribiendo $d=\alpha\sqrt{n/\log_2 n}$ y midiendo el tiempo en la unidad $\Xn=\sqrt{n\log_2 n}$, resulta (se prueba en el apéndice del paper y es fácil de comprobar):
\[
\frac{\log_2 T}{\Xn}\;\le\;\max\Bigl(\underbrace{\tfrac{a}{\alpha}}_{g_1(\alpha)},\ \underbrace{\tfrac{b}{\alpha}+\tfrac{\alpha}{2}}_{g_2(\alpha)}\Bigr).
\]

\begin{ejemplo}[con $a=10$, $b=6$]
\begin{center}
\begin{tabular}{rcccl}
\toprule
$\alpha$ & $g_1=10/\alpha$ & $g_2=6/\alpha+\alpha/2$ & máximo & comentario\\
\midrule
2 & 5{,}000 & 4{,}000 & 5{,}000 & $\alpha$ muy pequeño\\
3 & 3{,}333 & 3{,}500 & 3{,}500 & \\
$\sqrt{12}\approx3{,}464$ & 2{,}887 & 3{,}464 & \textbf{3{,}464} & el mejor\\
4 & 2{,}500 & 3{,}500 & 3{,}500 & \\
6 & 1{,}667 & 4{,}000 & 4{,}000 & $\alpha$ muy grande\\
\bottomrule
\end{tabular}
\end{center}
\end{ejemplo}

\subsection{La demostración}

\begin{teorema}\label{thm:opt}
Sean $a,b>0$ con $a\le 2b$. El mínimo sobre $\alpha>0$ de $\max(g_1,g_2)$ es $\sqrt{2b}$, y se alcanza en $\alpha=\sqrt{2b}$.
\end{teorema}
\begin{proof}
\emph{Paso 1: $g_2$ nunca baja de $\sqrt{2b}$.} Por la desigualdad entre la media aritmética y la geométrica,
\[
\frac b\alpha+\frac\alpha2\;\ge\;2\sqrt{\frac b\alpha\cdot\frac\alpha2}=\sqrt{2b},
\]
con igualdad exactamente cuando $b/\alpha=\alpha/2$, es decir, $\alpha=\sqrt{2b}$. Como el máximo es al menos $g_2$, \emph{ningún} $\alpha$ puede dar menos de $\sqrt{2b}$.

\emph{Paso 2: en $\alpha=\sqrt{2b}$ se alcanza.} Allí $g_2=\sqrt{2b}$ y
$g_1=a/\sqrt{2b}\le 2b/\sqrt{2b}=\sqrt{2b}$ porque $a\le 2b$. Así el máximo vale exactamente $\sqrt{2b}$.
\end{proof}

Con $b=6$: $\sqrt{12}\approx3{,}464$. Esto confirma el cálculo del paper.

\begin{aviso}
\textbf{Moraleja práctica.} Mientras $a\le 2b$, la constante final solo depende de $b$. Mejorar $a$ (el primer sumando) \emph{no sirve de nada} hasta haber reducido antes $b$. Si $a>2b$, el mínimo es $a/\sqrt{2(a-b)}$ (se obtiene igualando $g_1=g_2$).
\end{aviso}

\subsection{Qué pasaría si mejoramos los exponentes}

\begin{center}
\begin{tabular}{ccl}
\toprule
$(a,b)$ & constante & situación\\
\midrule
$(10,6)$ & $3{,}464$ & el preprint\\
$(8,6)$ & $3{,}464$ & bajar solo $a$: no cambia nada\\
$(10,4)$ & $2{,}887$ & bajar solo $b$ (condicional, §\ref{sec:cond})\\
$(8,4)$ & $2{,}828$ & bajar los dos (condicional)\\
\bottomrule
\end{tabular}
\end{center}

\section{Una mejora pequeña pero demostrada: contar bien}

\subsection{El problema que resuelve el Lema 6.1}

Se necesitan unos \emph{pesos} $c_0,c_1,\dots,c_H$ con una propiedad muy interesante. Para cada clase residual $z$ módulo $B$, sea $a_j(z)$ el número de vectores enteros de longitud$^2$ igual a $j$ que caen en la clase $z$. Se quiere que, para \emph{todas} las clases a la vez,
\[
c_0\,a_0(z)+c_1\,a_1(z)+\cdots+c_H\,a_H(z)=1.
\]
Es decir: con una misma receta de pesos, cada clase cuenta exactamente una vez.

\begin{ejemplo}[el caso más pequeño: $A=2$, $B=5$, un dígito]
Los vectores $(v,w)\in\mathbb Z^2$ se clasifican por $v+2w \bmod 5$.
\begin{itemize}
\item Longitud$^2=0$: solo $(0,0)$, que está en la clase $0$. Así $a_0(0)=1$ y $a_0(z)=0$ si $z\ne0$.
\item Longitud$^2=1$: los cuatro vectores $(\pm1,0),(0,\pm1)$ dan las clases $1,4,2,3$, una vez cada una. Así $a_1(z)=1$ para $z\neq0$ y $a_1(0)=0$.
\end{itemize}
Con $c_0=c_1=1$: para $z=0$ sale $1\cdot1+1\cdot0=1$, y para $z\ne0$ sale $1\cdot0+1\cdot1=1$. \emph{Funciona con $H=1$.}
\end{ejemplo}

\subsection{¿Cuántos pesos hacen falta?}

El preprint prueba que basta $H=\lfloor hN_0^2/12\rfloor$ con $N_0=4B$, usando un argumento con formas modulares: si una combinación no nula anulara todos esos coeficientes, tendría un cero de orden demasiado alto en el infinito, y eso la fuerza a ser cero. El número ``demasiado alto'' depende de un \emph{índice} $m_0$, que el preprint acota por $N_0^2$.

\paragraph{Mejora significativa.} Ese índice se puede calcular exactamente:
\[
m_0=[\mathrm{SL}_2(\mathbb Z):\Gamma_1(N)]=N^2\prod_{p\mid N}\Bigl(1-\frac1{p^2}\Bigr).
\]
\textit{¿Por qué?:} el grupo $\mathrm{SL}_2(\mathbb Z/N)$ tiene $N^3\prod(1-p^{-2})$ elementos, y $\Gamma_1(N)$ corresponde a un subgrupo de tamaño $N$. Dividir da el índice.

Como $N_0=4B$ con $B$ impar, el factor del primo 2 aporta $3/4$, y queda
\[
H_h\le h\,B^2\quad\text{(en vez de } \tfrac43hB^2\text{)}.
\]

\begin{aviso}
Es una mejora de un factor constante. Como ese número solo entra en la longitud de unas tablas, no cambia ningún exponente del algoritmo. Es correcta, pero significativa.
\end{aviso}

\section{Una observación experimental interesante}\label{sec:cond}

Calculamos, con álgebra exacta, el valor \emph{real} más pequeño de $H$ que funciona:

\begin{center}
\begin{tabular}{rrr}
\toprule
$B$ & $H$ mínimo real & cota teórica ($\approx B^2$)\\
\midrule
5 & 1 & 25\\
17 & 5 & 289\\
65 & 29 & 4\,225\\
145 & 73 & 21\,025\\
257 & 136 & 66\,049\\
401 & 218 & 160\,801\\
\bottomrule
\end{tabular}
\end{center}

El mínimo real crece como $B/2$, \textbf{no} como $B^2$: la cota teórica es muy pesimista. Esto lleva a:

\begin{aviso}
\textbf{Conjetura (aún no demostrada).} $H_h\le hB$ para todo $A$ par y $h\ge1$.
\end{aviso}

Si fuera cierta, las tablas del algoritmo serían del tamaño de $B$ en vez de $B^2$; el exponente $b$ bajaría de 6 a 4, y por el Teorema~\ref{thm:opt} y su variante, la constante pasaría de $3{,}464$ a $\approx2{,}89$. Pero es solo una conjetura apoyada en casos pequeños; falta la demostración y habría que comprobar que $B$ no aparece en otras partes del coste.

\section{Una idea que \emph{no} funciona}

El segundo sumando contiene $n^{d/2}$, que viene de repartir cada intervalo en unas $\Xn$ ``escalas'', cada una el doble de fina que la anterior. Idea: usar escalas que sean $2^\kappa$ veces más finas, para necesitar menos escalas.

Pero hay un precio oculto: con escalas más espaciadas, hace falta una extrapolación mucho más precisa, y eso obliga a trabajar con números de $2^{O(\kappa)}$ bits. Siguiendo la contabilidad del propio preprint, ese coste extra crece más rápido (aproximadamente $\kappa^{4{,}3\,d}$) que el ahorro (un factor $\kappa^d$). El resultado neto es \textbf{peor}, y el valor óptimo es el de siempre, $\kappa=1$.

\begin{aviso}
Es un resultado negativo bajo una contabilidad concreta, no una prueba de que sea imposible mejorar ese factor por otro camino. Se incluye porque saber qué \emph{no} funciona también es información.
\end{aviso}

\section{Comprobaciones}

Estas son verificaciones independientes que cualquiera puede repetir:

\begin{itemize}
\item \textbf{Una curva de ejemplo.} En $y^2=x^3+x+1$ sobre $\mathbb F_{13}$ hay 18 puntos y $(4,2)$ tiene orden 9, como dice el Ejemplo~3.3.
\item \textbf{El Ejemplo 6.2.} Con $A=2$, $h=2$ los pesos $c_0=1$, $c_2=-15$, $c_{66}=1/3$ funcionan: la clase cero da $1$, y todas las demás dan $-15+48/3=1$. Se comprobó por enumeración en las 25 clases.
\item \textbf{El aislamiento (Lema 4.1).} Probamos por fuerza bruta que la escritura ``equilibrada'' de un número es la de menor longitud, y que la siguiente es mayor en al menos 2. La brecha 2 se alcanza, así que el lema no se puede mejorar.
\item \textbf{La inversión módulo $p^{e+1}$.} Si $ab\equiv1\pmod p$, entonces $b\sum_{j=0}^{e}(1-ab)^j$ es el inverso de $a$. Demostración: con $u=1-ab$ divisible por $p$, el producto es $(1-u)\sum u^j=1-u^{e+1}=1$.
\item \textbf{La constante converge muy despacio.} Los parámetros del algoritmo dan $\log_2Y/\Xn\to1/\sqrt{12}\approx0{,}289$, pero el error relativo decae como $1/\sqrt{\log n}$. Para $n=10^8$ el cociente vale $0{,}39$, aún lejos. Así, $\sqrt{12}$ es una constante \emph{asintótica}: no dice nada sobre el comportamiento con tamaños criptográficos reales (unos 256 bits).
\end{itemize}

\section{Resumen}

\begin{center}
\begin{tabular}{p{5.2cm}p{3.4cm}p{4.8cm}}
\toprule
Resultado & Estatus & Que significa\\
\midrule
Constante óptima $\sqrt{2b}$ & Demostrado & Balancín entre dos sumandos\\
Índice exacto en el Lema 6.1 & Demostrado & Mejora constante, no de exponente\\
Ejemplos 3.3, 6.2, 7.1 y Lema 4.1 & Comprobado & Aritmética y fuerza bruta\\
$H_{\min}\approx B/2$ & Empírico & Dato que sugiere una conjetura\\
Conjetura $H_h\le hB$ y constante $\approx2{,}89$ & Condicional & Falta demostrarla\\
Escalas $2^\kappa$ & Descartado & El coste oculto supera al ahorro\\
Teorema principal del preprint & \textbf{No ha sido verificado} & Requiere revisión humana experta\\
\bottomrule
\end{tabular}
\end{center}

\section*{Glosario mínimo}

\begin{description}
\item[Curva elíptica] conjunto de puntos con una suma bien definida.
\item[Logaritmo discreto] dados $P$ y $Q=[x]P$, hallar $x$.
\item[Subexponencial] más lento que un polinomio, pero mucho más rápido que $\sqrt q$.
\item[Red elíptica] familia de valores que codifica las relaciones entre múltiplos de puntos.
\item[Función theta] suma infinita con exponentes cuadráticos; aquí sirve para evaluar sumas enormes sin enumerarlas.
\item[Forma modular] función con simetrías muy fuertes; aquí se usa para acotar cuántos pesos hacen falta.
\end{description}

\end{document}